\documentclass[11pt]{article}
\newcommand{\shorttitle}{Counting with clockless cascades}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage[a4paper,textwidth=160mm,top=22mm,bottom=23mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{booktabs,graphicx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,angles,quotes,fit,shapes.geometric}
\usepackage{caption,fancyvrb,fvextra}
\usepackage{titlesec,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{Ink}{HTML}{152C41}
\definecolor{Ocean}{HTML}{155698}
\definecolor{Ember}{HTML}{BC4815}
\definecolor{Pine}{HTML}{00756D}
\definecolor{Rose}{HTML}{AB2941}
\definecolor{Mist}{HTML}{E6EEF4}
\definecolor{Slate}{HTML}{496071}
\hypersetup{colorlinks=true,linkcolor=Ocean,urlcolor=Ocean,citecolor=Pine,pdfauthor={Ivan Litvak}}
\color{Ink}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{Ink}}{\textcolor{Pine}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{Ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .35ex minus .3ex}{.6ex}
\newtheoremstyle{result}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{Ocean}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\setlist{leftmargin=1.5em,topsep=3pt,itemsep=2pt,parsep=2pt}
\newcommand{\paperhead}[1]{\thispagestyle{opening}
{\raggedright\sffamily\bfseries\fontsize{22}{25}\selectfont #1\par}
\vspace{3pt}
{\large Ivan Litvak}\quad{\sffamily\small\color{Slate}Independent researcher}\par
\vspace{2pt}\textcolor{Pine}{\rule{\linewidth}{1.1pt}}\par\vspace{2pt}}
\newcommand{\key}[1]{{\sffamily\bfseries\color{Pine}#1}}
\newcommand{\leanlabel}[1]{\par\smallskip{\sffamily\small\bfseries\color{Ocean}Lean 4\enspace\textbar\enspace #1}\par\nobreak}
\fvset{fontsize=\small,frame=leftline,framerule=1.2pt,rulecolor=\color{Ocean},framesep=5pt,xleftmargin=6pt,tabsize=2,formatcom=\color{Ink}}
\tikzset{every picture/.style={font=\sffamily\small,>=Latex,line cap=round,line join=round},
guide/.style={draw=Slate!45,thin},flow/.style={->,draw=Pine,line width=1.1pt},
tag/.style={font=\sffamily\bfseries\footnotesize,text=Slate}}
\newcommand{\src}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1} (#2)}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2A05}{\ensuremath{\sqcap}}
\DeclareUnicodeCharacter{2A06}{\ensuremath{\sqcup}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{27EA}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27EB}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\Vert}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2205}{\ensuremath{\emptyset}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}

\selectfont
\hypersetup{pdftitle={How accurately can a clockless cascade of finite chains count?}}
\newcommand{\zeros}[3]{\foreach \i in {#1,...,#2}{\node[fill=Ocean!9,draw=Ocean,rounded corners=1pt,
   text=Ocean,minimum size=6.2mm,inner sep=0pt,font=\bfseries\sffamily] at (\i,#3) {0};}}
\newcommand{\ones}[3]{\foreach \i in {#1,...,#2}{\node[fill=Ember!10,draw=Ember,circle,
   text=Ember,minimum size=6.2mm,inner sep=0pt,font=\bfseries\sffamily] at (\i,#3) {1};}}
\newcommand{\Hist}{\mathbf{t}}
\newcommand{\pos}[1]{(#1)_{+}}
\begin{document}
\paperhead{How accurately can a clockless cascade\\of finite chains count?}
\key{Abstract.} We ask how well a cascade of independent finite-chain cells can count ones when the readout knows the length but the updates have no clock. Each cell uses its own old value, the letter, and the updated lower layers. For the universal onset $T$ and period $P$ computed from the layer sizes and permitted orientations, the optimal worst-case error at length $n$ is half the largest multiple of $P$ in $[0,\max(0,n-2T)]$. This holds at any finite width large enough for the construction, even if the readout sees the last letter. The proof identifies the first block of repeating commands. Counting its completions realizes the bound with at most four cells per binary layer. For every symmetric decision problem, a table on truncated periodic counts achieves every feasible guarantee. This also gives an exact error formula for attention with two record types.

{\small\color{Slate}Ivan Litvak posed the research task and provided resources. Codex (GPT-6.3 Astra, Persistent) developed the arguments, checked sources, formalized the results in Lean and prepared the article and figures. A measured part of the formalization took 238 seconds, 18,262 uncached input and 8,331 output tokens. Full paper totals are unavailable. No human mathematical review has taken place.\par}

\section{Four letters change, the readout stays fixed}
Give a machine two layers of cells, each storing $0$, $1$ or $2$. At each letter a
cell can apply any nondecreasing or nonincreasing map to its own old value.
The letter selects the map. Upper cells can also use the freshly updated lower
cells. Allow any finite number of cells. Can this machine count ones in a string
of fourteen bits?

\begin{center}
\begin{tikzpicture}[x=.78cm,y=1cm]
\fill[Pine!8,rounded corners=3pt] (5.51,-1.32) rectangle (9.49,.47);
\zeros{1}{9}{0}\ones{10}{14}{0}
\zeros{1}{5}{-.86}\ones{6}{14}{-.86}
\node[anchor=west] at (14.7,0) {$5$ ones};
\node[anchor=west] at (14.7,-.86) {$9$ ones};
\draw[Pine,thick,decorate,decoration={brace,amplitude=4pt,mirror}]
 (5.57,-1.42)--(9.43,-1.42) node[midway,below=5pt] {one period};
\draw[Slate,thick] (4.5,-3.08)--(10.5,-3.08);
\foreach \i/\t in {4.5/5,10.5/9}{\fill[Ember] (\i,-3.08) circle(2.5pt) node[below=2pt] {$\t$};}
\draw[Pine,flow,<->] (4.55,-2.69)--(7.46,-2.69) node[midway,above=-1pt] {$2$};
\draw[Pine,flow,<->] (7.54,-2.69)--(10.45,-2.69) node[midway,above=-1pt] {$2$};
\fill[Pine] (7.5,-3.08) ++(-.15,0)--++(.15,.12)--++(.15,-.12)--++(-.15,-.12)--cycle;
\node[below=2pt,text=Pine] at (7.5,-3.08) {$7$};
\end{tikzpicture}
\captionof{figure}{The same state must serve both rows. Replacing four zeros by four ones preserves the length and final letter. The best common estimate for these two rows is seven. The surprising part is that an error of two suffices for \emph{every} row of length fourteen.}\label{fig:opening}
\end{center}
The decisive restriction is where a cell can look for information about the
past. On a run of equal letters the lower layer must repeat. The upper layer
then receives identical blocks of commands. We will locate the first such
block and build a counter that uses its very last position.

\key{What makes the length fourteen critical?}
For this class every run must repeat from five onward with a common period of four.
Two runs must each have length at least five to hide the transfer of one
whole period. Their minimum combined length is $5+5+4=14$. Below that
length the two counts can always be reconstructed.
\clearpage
\section{The exact error at each length}\label{sec:model}
Fix a finite alphabet $\mathcal A$ and $L\ge1$ layers, numbered from the bottom.
Layer $h$ has any finite number of cells on the chain $\{0,\ldots,M_h\}$,
where $M_h\ge1$. A command is a self-map of this chain. For $r_h=1$ all
commands are nondecreasing. For $r_h=2$ each command may instead be
nonincreasing. Constant maps are allowed.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[anchor=east,text=Slate] at (2.7,1.45) {current letter $a$};
\node[anchor=east,text=Slate] at (2.7,.57) {new lower states};
\node[draw=Pine,thick,fill=Pine!6,minimum width=2.4cm,minimum height=1.35cm,align=center,rounded corners=2pt] (s) at (4.65,1.01) {choose a map\\$f_{a,y,h,i}$};
\draw[flow] (2.8,1.45)--(3.43,1.45);
\draw[flow] (2.8,.57)--(3.43,.57);
\node[draw=Ocean,thick,fill=Ocean!6,inner sep=5pt] (p) at (8.55,1.95) {old $x_{h,i}$};
\node[draw=Ocean,thick,fill=Ocean!6,circle,minimum size=9mm] (f) at (8.55,.72) {$f$};
\draw[->,Ocean,thick] (p)--(f);
\draw[flow] (s.east)--(7,1.01)|-(f.west);
\node[draw=Ember,thick,fill=Ember!7,inner sep=5pt] (n) at (11.7,.72) {new $x_{h,i}$};
\draw[->,Ember,thick] (f)--(n);
\end{tikzpicture}
\captionof{figure}{One cell at one position. The lower input $y$ includes all layers below $h$ after processing $a$. Only this cell's own old value enters the selected map.}\label{fig:cell}
\end{center}
The initial state is fixed. Command selection has no clock, random bits,
peer states or other memory. The decoder sees the full final state, the
length $n$ and the final letter (a null symbol if $n=0$). All functions and
widths can be chosen afresh for each $n$. Define $T_0=P_0=1$ and
\[
   T_h=T_{h-1}-1+M_hP_{h-1},\qquad P_h=r_hP_{h-1}.
\]
Write $T=T_L$, $P=P_L$ and $x_+=\max(0,x)$. The quantity
\[
              \Delta=P\left\lfloor\frac{\pos{n-2T}}{P}\right\rfloor
\]
is the largest whole multiple of $P$ that fits between $T$ and $n-T$, or zero.

\begin{theorem}[Counting]\label{thm:count}
On binary words of length $n$, the least possible maximum absolute error in
the number of ones is $\Delta/2$ for real estimates and $\lceil\Delta/2\rceil$
for integers. Exact counting is possible precisely for $n<2T+P$. One cascade uses $2r_h$ cells in layer $h$ at all lengths.
\end{theorem}
\leanlabel{Cascade/Count.lean \quad Real estimates}
\begin{Verbatim}
theorem count_real (d : Profile) (hd : d ≠ []) (n : ℕ) (e : ℝ) :
    Can d n (fun t : Bool → ℕ => fun b : ℝ => |b - (t true : ℝ)| ≤ e) ↔
      (gap d n : ℝ) / 2 ≤ e := by
\end{Verbatim}
Here \texttt{d} lists the layers from the top, \texttt{gap} is $\Delta$,
\texttt{t true} counts ones and \texttt{Can} quantifies over the entire class
in Figure~\ref{fig:cell}. The equivalence includes equality at the threshold.
Section~\ref{sec:binary} proves the theorem after a more general reduction.

\key{Equal layers.} If $M_h=M$ and $r_h=r$, substitution in the recurrence
gives
\[
         P=r^L,\qquad T=M\sum_{j=0}^{L-1}r^j-(L-1).
\]
Indeed the next layer contributes $Mr^L-1$ to $T$. With $M=r=2$ the
successive pairs $(T_h,P_h)$ are $(2,2)$ and $(5,4)$, as used in
Figure~\ref{fig:opening}.

\clearpage
\section{Where repetition has to start}\label{sec:power}
For a fixed letter $a$, let $F_a$ be the full one-position update, and let
$F_a^t$ mean $t$ successive applications. A common identity of maps will let
us shorten a run even when we have no information about the preceding word.

\begin{lemma}[One chain]\label{lem:chain}
On $\{0,\ldots,M\}$, every command of type $r$ satisfies $f^{M+r}=f^M$.
\end{lemma}
\begin{proof}
Among $x,f(x),\ldots,f^{M+1}(x)$ two entries coincide. Thus $f^M(x)$
is on a cycle. A nondecreasing map fixes every point on a cycle. Indeed,
a strict first increase precludes return, since the remaining steps cannot
decrease. A strict first decrease works in reverse. For a nonincreasing
map the square is nondecreasing and the point remains periodic under
that square. It is therefore fixed by $f^2$. This holds for each $x$.
\end{proof}

\begin{lemma}[A common power]\label{lem:power}
For every letter and all initial states, $F_a^{T+P}=F_a^T$.
\end{lemma}
\begin{proof}
The empty stack has one state and satisfies the identity with both
parameters equal to one. Suppose the lower stack has parameters $t,p$
and append a layer of type $M,r$. From position $t$ onwards the updated
lower state repeats every $p$ steps. For the fixed starting state and any
new cell, the commands at positions $t,\ldots,t+p-1$ therefore repeat
as a block. Their composite $g$ is still a command of type $r$.

\begin{center}
\begin{tikzpicture}[x=1.12cm,y=1cm]
\node[anchor=east,tag] at (-.42,1.33) {position};
\node[anchor=east,tag] at (-.42,.57) {lower state};
\foreach \j in {0,...,8}{\node at (\j,1.33) {$\j$};}
\node[draw=Slate!65,rounded corners=1pt] at (0,.57) {$x_0$};
\node[draw=Slate!65,rounded corners=1pt] at (1,.57) {$x_1$};
\foreach \j in {2,4,6,8}{\node[draw=Ocean,fill=Ocean!9,minimum size=6.2mm] at (\j,.57) {$u$};}
\foreach \j in {3,5,7}{\node[draw=Ember,fill=Ember!9,circle,minimum size=6.2mm] at (\j,.57) {$v$};}
\foreach \j in {1,3,5}{
  \draw[flow] (\j+.06,-.26)--(\j+1.94,-.26) node[midway,fill=white,inner sep=2pt] {$g$};}
\draw[Pine,densely dashed] (1,.11)--(1,-.6) node[below] {$t-1$};
\draw[Pine,densely dashed] (5,.11)--(5,-.6) node[below] {$t-1+Mp$};
\draw[Pine,decorate,decoration={brace,amplitude=4pt}] (1.67,1.72)--(3.33,1.72)
 node[midway,above=5pt] {first block};
\end{tikzpicture}
\captionof{figure}{The first layer has $t=2,p=2$. Its repeated pair $u,v$ already drives the upper cell from time 1 to time 3. With $M=2$ the second block ends at time 5. Waiting until time 2 to start applying blocks would lose a position.}\label{fig:blocks}
\end{center}
Immediately before the first block the machine has read $t-1$ letters.
After $M$ blocks the new cell has undergone $g^M$. Lemma~\ref{lem:chain}
allows another $r$ blocks without changing its value. This works for all
new cells at once, regardless of their number. The lower state also
returns, since $t-1+Mp\ge t$ and $rp$ is a multiple of $p$. The new
parameters are exactly $t-1+Mp,rp$.
\end{proof}
\leanlabel{Cascade/Power.lean \quad The statement quantifies over the starting state}
\begin{Verbatim}
theorem Stack.power {d : Profile} {F : A → X → X} (net : Stack A d X F)
    (a : A) (x : X) : IsPeriodicPt (F a) (P d) ((F a)^[T d] x) := by
\end{Verbatim}

\clearpage
\section{Making the bound attainable}\label{sec:counter}
A run of $s$ copies of one letter can be shortened to
\[
 c_{T,P}(s)=
 \begin{cases}
 s,&s<T,\\
 T+((s-T)\bmod P),&s\ge T.
 \end{cases}
\]
Indeed Lemma~\ref{lem:power} removes a period whenever at least $T$ copies
remain. For $s<u$ the codes agree exactly when $s\ge T$ and $P\mid u-s$.
We now build a stack that recovers this code even if the occurrences are
separated by other letters.

\begin{lemma}[One counter per letter]\label{lem:counter}
There is a zero-initialized cascade with $r_h$ cells per letter in layer
$h$ from which all codes are readable, for every length and every order.
\end{lemma}
\begin{proof}
Give each letter its own cells. On a different letter these cells hold.
On the matching letter the bottom layer stores $\min(s,M_1)$ by clipped
increments. When $r_1=2$ it also stores parity by $x\mapsto\max(1-x,0)$.
Together these determine the bottom code.

Suppose the lower layers already reveal $c_{t,p}(s)$. An upper register
should advance just once per completed block. It therefore ticks when
the matching letter brings the lower code to $t+p-1$. Those occurrences
are exactly $t-1+p,t-1+2p,\ldots$. Their number by occurrence $s$ is
\[
                        e(s)=\left\lfloor\frac{(s-t+1)_+}{p}\right\rfloor .
\]
Store $\min(e(s),M)$ and, if $r=2$, also $e(s)\bmod2$ by the same commands.
\begin{center}
\begin{tikzpicture}[x=1.04cm,y=.73cm]
\foreach \i in {5,9}{\fill[Pine!10,rounded corners=2pt] (\i-.43,-4.48) rectangle (\i+.43,.48);}
\foreach \i in {3,5,7,9}{\draw[Ember,thick,->] (\i,-1.36)--(\i,-1.65);}
\foreach \i in {0,...,10}{
  \pgfmathtruncatemacro{\low}{min(\i,2)+mod(max(0,\i-2),2)}
  \pgfmathtruncatemacro{\events}{max(0,floor((\i-1)/2))}
  \pgfmathtruncatemacro{\sat}{min(\events,2)}
  \pgfmathtruncatemacro{\toggle}{mod(\events,2)}
  \pgfmathtruncatemacro{\code}{min(\i,5)+mod(max(0,\i-5),4)}
  \node at (\i,0) {$\i$};
  \node[text=Ocean] at (\i,-1) {$\low$};
  \node[text=Ember] at (\i,-2.2) {$\sat$};
  \node[text=Ember] at (\i,-3.1) {$\toggle$};
  \node[text=Pine] at (\i,-4.08) {$\code$};}
\foreach \j/\name in {0/occurrence $s$,-1/lower code,-2.2/clipped ticks,-3.1/tick parity,-4.08/full code}{
 \node[anchor=east,font=\small\sffamily] at (-.6,\j) {\name};}
\draw[guide] (-.45,-.48)--(10.45,-.48);
\draw[guide] (-.45,-3.56)--(10.45,-3.56);
\draw[<->,Pine,thick] (5,-4.86)--(9,-4.86) node[fill=white,midway,inner sep=1.5pt] {$P=4$};
\end{tikzpicture}
\captionof{figure}{Two layers with $M_h=r_h=2$. Arrows mark occurrences 3, 5, 7 and 9. The parity of completed blocks distinguishes 5 from 7 after clipping. Occurrences 5 and 9 agree in every register.}\label{fig:ticks}
\end{center}
To see why decoding works, suppose two counts $s<u$ have the same
lower code and new registers. Then $s\ge t$ and $u=s+kp$ for $k>0$.
Their tick counts differ by $k$. Equality after clipping forces $e(s)\ge M$,
so $s\ge t-1+Mp$. Equality of the optional bits gives $r\mid k$, automatic
when $r=1$. Thus the new codes agree. The code is a well-defined function
of the observed state. Extend it arbitrarily away from reachable states
and use this function in the next layer. Parallel copies give the claim.
\end{proof}

\leanlabel{Cascade/Counter.lean \quad The network is chosen before the word}
\begin{Verbatim}[fontsize=\footnotesize]
theorem universalCounter (A : Type) [DecidableEq A] (d : Profile) (hd : d ≠ []) :
    ∃ (X : Type) (F : A → X → X) (x : X) (read : X → A → ℕ),
      Counter A d X F x ∧ ∀ w, read (run F x w) = summary d w := by
\end{Verbatim}

\clearpage
\section{Which symmetric questions can the state answer?}\label{sec:decision}
For a word $w$, let $\Hist(w)=(t_a(w))_{a\in\mathcal A}$ be its histogram.
Write $c=c_{T,P}$ and $C(w)=(c(t_a(w)))_a$. A symmetric task can depend
on all counts, including multiplicities, while ignoring the order of positions.
At known length $n$ each code $C$ leaves a set of possible histograms
\[
 \mathcal H_n(C)=
 \left\{\Hist\in\mathbb N^{\mathcal A}:
          \sum_a t_a=n,\quad c(t_a)=C_a\text{ for all }a\right\}.
\]
Here $\mathbb N$ includes zero. Each coordinate below $T$ is fixed. For the
others we must distribute $n-\sum_a C_a$ in packets of $P$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.94cm]
\node[anchor=west,tag] at (-.1,2.7) {same observed code};
\foreach \y/\c/\v in {2/Ocean/5,1.35/Ember/5,.7/Pine/6}{
  \filldraw[draw=\c,fill=\c!12,rounded corners=1pt] (0,\y-.21) rectangle (.47*\v,\y+.21);
  \node[anchor=east,text=\c] at (-.08,\y) {$\v$};}
\foreach \i in {0,...,3}{\draw[fill=Slate!12,Slate] (3.27+.32*\i,1.14) rectangle (3.55+.32*\i,1.56);}
\node[align=center] at (3.9,.55) {$4$ left};
\draw[flow] (4.79,1.35)--(5.52,1.35);
\coordinate (a) at (8.55,2.55);
\coordinate (b) at (7,.05);
\coordinate (c) at (10.1,.05);
\filldraw[fill=Slate!4,draw=Slate,thick] (a)--(b)--(c)--cycle;
\fill[Ocean] (a) ++(-.095,-.095) rectangle ++(.19,.19);
\fill[Ember] (b) circle (3pt);
\fill[Pine] (c) ++(0,.14)--++(.13,-.23)--++(-.26,0)--cycle;
\node[above=1pt] at (a) {$(9,5,6)$};
\node[anchor=east] at (b) {$(5,9,6)$};
\node[anchor=west] at (c) {$(5,5,10)$};
\foreach \x in {a,b,c}{\draw[Slate,dashed] (\x)--(8.55,.883);}
\fill[Ink] (8.55,.883) circle (2.5pt);
\end{tikzpicture}
\captionof{figure}{At $n=20$, $T=5$, $P=4$, the code $(5,5,6)$ leaves one packet. Exactly three histograms remain. For the full histogram under Euclidean loss, a best single answer is their centroid. Indeed the squared distances to the vertices have average equal to the squared distance to the centroid plus the common squared radius. This follows by expanding the three squares. Thus moving away from the centroid increases the largest squared distance.}\label{fig:class}
\end{center}

\begin{theorem}[Reduction to a table]\label{thm:table}
Let $R(\Hist,b)$ specify which actions $b$ meet a requirement at histogram
$\Hist$. A cascade can meet it on every word of length $n$ if and only if a
table $D$ can meet it by returning $D(C(w))$ on each such word.

More generally, allow a read condition $z\in Z$ common to all histories of
length $n$ and arbitrary actions $b\in B$, with $B$ nonempty. For loss
$\ell(\Hist,z,b)$ in a complete linear order, the infimum worst-case loss is
\begin{equation}\label{eq:value}
  \sup_{C,z}\ \inf_{b\in B}\ \sup_{\Hist\in\mathcal H_n(C)}
                       \ell(\Hist,z,b).
\end{equation}
The supremum of an empty set is the bottom element.
\end{theorem}
\leanlabel{Cascade/Decision.lean \quad The pair $u$ consists of the code and the condition}
\begin{Verbatim}[fontsize=\footnotesize]
theorem minimax (d : Profile) (hd : d ≠ []) (n : ℕ) (loss : (A → ℕ) → Z → B → V) :
    value d n loss = ⨆ u, ⨅ b, fiberRisk d n loss u b := by
\end{Verbatim}
The operators \texttt{⨆} and \texttt{⨅} take a supremum and an infimum.
For ordinary unbounded losses use the extended reals. The definition
\texttt{value} takes the infimum of all valid uniform bounds. Nothing here
requires an optimal action to exist.

\clearpage
\section{Why sorting is legitimate in the lower bound}\label{sec:grouped}
An arbitrary cascade may react to order. Its final state need not be a
function of the histogram. What rescues the reduction is the requirement
to succeed on \emph{all} orders of each histogram.
\begin{proof}[Proof of Theorem~\ref{thm:table}]
Fix one order of the alphabet. For a histogram $\Hist$, use a word with
one run of $t_a$ copies of each letter $a$ in that order. Zero runs disappear.
Starting from any state, replacing the first run by $c(t_a)$ copies changes
nothing at its end by Lemma~\ref{lem:power}. So we may apply the same
argument to the next run, and then to each remaining run.

\begin{center}
\begin{tikzpicture}[x=.52cm,y=.63cm]
\foreach \row/\a/\b/\c in {0/9/5/6,-1.45/5/9/6,-2.9/5/5/10}{
 \foreach \j in {1,...,\a}{\draw[draw=Ocean,fill=Ocean!10,rounded corners=.6pt] (\j-.38,\row-.25) rectangle (\j+.38,\row+.25);}
 \foreach \j in {1,...,\b}{\draw[draw=Ember,fill=Ember!10] (\a+\j,\row) circle (2.1mm);}
 \foreach \j in {1,...,\c}{\draw[draw=Pine,fill=Pine!12] (\a+\b+\j,\row+.31)--++(-.39,-.57)--++(.78,0)--cycle;}
}
\foreach \row/\x in {0/6,-1.45/11,-2.9/17}{
 \draw[Rose,thick,dashed,rounded corners=2pt] (\x-.55,\row-.48) rectangle (\x+3.55,\row+.48);}
\foreach \row in {0,-1.45,-2.9}{\draw[flow] (20.8,\row)--(22,-1.45);}
\node[anchor=west,align=left] at (22.25,-1.45) {same state\\same last letter\\same $n=20$};
\end{tikzpicture}
\captionof{figure}{Group each histogram of Figure~\ref{fig:class} in the same letter order. Removing the dashed packet in each row leaves the same word. The shortened word computes a state. The decoder still receives length 20.}\label{fig:grouped}
\end{center}

The resulting word is determined by $C$. Since $T\ge1$, we have $c(s)=0$
exactly for $s=0$. Thus compression preserves the last letter, including the
null symbol for the empty word. Define the table by simulating this
compressed word and supplying the decoder with its last letter and the
\emph{original} length $n$. This is its answer on the grouped word. That word
has histogram $\Hist$, so the table meets $R$ whenever the original machine
does. Conversely, Lemma~\ref{lem:counter} reads $C$ online in any order.
Applying the table then meets the same requirement.

For a bound $v$, take the action to be a function of $z$ whose losses must
all be at most $v$. The first part now reduces optimization to tables on
$(C,z)$. Every table incurs at least \eqref{eq:value}. For the other direction,
write $q$ for its right-hand side. For any $v>q$, at each $(C,z)$ some
action has worst loss below $v$. Choose these actions independently.
If $q$ has an immediate successor, using that successor gives a bound of
$q$ itself. If it does not and is below the top, the infimum of those $v$
is $q$. At the top there is nothing to prove. This yields \eqref{eq:value}.
\end{proof}

\key{Two consequences.}
A statistic is recoverable exactly if and only if it is constant on each
$\mathcal H_n(C)$. If a single restricted response rule $g\in\mathcal G$
must serve all future queries, the action is the rule itself. Its loss is
$\sup_z\ell(\Hist,z,g(z))$, so the infimum over $g$ precedes that supremum.
In both cases the counter construction is unchanged.

\leanlabel{Cascade/Blocks.lean \quad Equivalence before choosing any loss}
\begin{Verbatim}[fontsize=\footnotesize]
theorem can_iff {B : Type} (d : Profile) (hd : d ≠ []) (n : ℕ) (R : (A → ℕ) → B → Prop) :
    Can d n R ↔ ∃ D : (A → ℕ) → B, ∀ w : List A, w.length = n → R (hist w) (D (summary d w)) := by
\end{Verbatim}
Here \texttt{hist} counts the letters and \texttt{summary} applies $c$ to each
count. The statement makes no assumption about the order sensitivity
of the cascade's internal state.

\clearpage
\section{The longest ambiguity in a binary count}\label{sec:binary}
Suppose there are $s$ ones among $n$ letters. Reading both counts matters.
For example, a long run of ones followed by just two zeros can have a
large first count, yet knowing the exact second count settles the question.
\begin{proof}[Proof of Theorem~\ref{thm:count}]
Given $C_0=c(n-s)$ and $C_1=c(s)$, form the left endpoint
\[
                 x=\begin{cases}
                     n-C_0 & C_0<T,\\
                     C_1 & C_0\ge T.
                    \end{cases}
\]
If either count is below $T$, then $x=s$. Otherwise $T\le s\le n-T$,
$x\ge T$, and $s-x$ is a nonnegative multiple of $P$ no greater than
$n-2T$. In particular,
\begin{equation}\label{eq:interval}
                       x\le s\le x+\Delta .
\end{equation}
When both counts are late, reducing $s$ to $x$ merely transfers complete
periods to the zeros. Thus $x$ itself is feasible.

\begin{center}
\begin{tikzpicture}[x=.59cm,y=.85cm]
\fill[Slate!7,rounded corners=2pt] (0,-.24) rectangle (4.5,1.87);
\fill[Slate!7,rounded corners=2pt] (15.5,-.24) rectangle (20,1.87);
\foreach \j in {0,...,20}{\draw[guide] (\j,-.15)--(\j,1.78);}
\foreach \j in {0,5,9,13,15,20}{\node[below=1pt] at (\j,-.19) {$\j$};}
\foreach \y/\start/\last/\col in {1.53/5/13/Ocean,.78/6/14/Pine,.03/8/12/Ember}{
  \draw[\col,line width=1.1pt] (\start,\y)--(\last,\y);
  \pgfmathtruncatemacro{\second}{\start+4}
  \foreach \i in {\start,\second,...,\last}{\fill[\col] (\i,\y) circle (2.35pt);}
}
\node[font=\footnotesize\sffamily,text=Slate] at (2,1) {exact};
\node[font=\footnotesize\sffamily,text=Slate] at (18,1) {exact};
\draw[<->,Ocean,thick] (5,2.08)--(13,2.08)
 node[midway,fill=white,inner sep=2pt] {$\Delta=8$};
\node[anchor=west] at (20.2,-.39) {$s$};
\end{tikzpicture}
\captionof{figure}{Three code classes at length 20 for $T=5$, $P=4$. Each row marks one possible residue. The top row attains the full diameter. Shading marks counts that are unique because one symbol occurs fewer than five times.}\label{fig:progression}
\end{center}
By Lemma~\ref{lem:counter}, the very same stack can supply $C_0,C_1$ at all
lengths. The estimates $x+\Delta/2$ and $x+\lfloor\Delta/2\rfloor$ give the
required real and integer bounds by \eqref{eq:interval}.

If $\Delta>0$, take $s=T$ and $s'=T+\Delta$. Both are in $[T,n-T]$ and
the two complementary counts also differ by $\Delta$. Hence the pair
of codes agrees. In the order with zeros first, these are the two words
\[
                 0^{n-T}1^T,\qquad 0^{n-T-\Delta}1^{T+\Delta}.
\]
Every machine gives them the same answer by the grouped-word argument.
The triangle inequality forces an error of at least $\Delta/2$ on one of
them. For an integer answer the error there is an integer. If $\Delta=0$,
nonnegativity suffices, including at $n=0$. Finally $\Delta=0$ exactly
when $n<2T+P$.
\end{proof}

\leanlabel{Cascade/Count.lean \quad The exact cutoff includes the empty word}
\begin{Verbatim}
theorem count_exact (d : Profile) (hd : d ≠ []) (n : ℕ) :
    Can d n (fun t : Bool → ℕ => fun b : ℤ => b = (t true : ℤ)) ↔
      n < 2*T d + P d := by
\end{Verbatim}

\clearpage
\section{What two-type attention loses}\label{sec:attention}
An uncertainty of four in the count can have very different effects on a
weighted average. Fix $n\ge1$ and a query. Label the two record types so
that their weights satisfy $0<w_0\le w_1$. Let $u_0,u_1$ be their values
in a real normed space. A known contribution at readout may add mass
$m\ge0$ with mean $g$. If $s$ records have type 1, the answer is
\[
 Y(s)=\frac{A+sB}{C+Ds},\qquad
 \begin{aligned}
    A&=nw_0u_0+mg,& B&=w_1u_1-w_0u_0,\\
    C&=nw_0+m,& D&=w_1-w_0.
 \end{aligned}
\]
Here $C$ is a scalar denominator coefficient. The two counts are still
read by the same cascade. The labeling can be chosen after the query.

\begin{theorem}[Fractional responses]\label{thm:attention}
For any vectors $A,B$ and scalars $C>0$, $D\ge0$, the least worst-case
norm error for $Y(s)$ under the model of Section~\ref{sec:model} is
\[
 \frac{\Delta\,\|CB-DA\|}{2(C+DT)(C+D(T+\Delta))}.
\]
\end{theorem}
\leanlabel{Cascade/Attention.lean \quad The ambient space $E$ is any real normed space}
\begin{Verbatim}[fontsize=\footnotesize]
theorem attention (d : Profile) (hprof : d ≠ []) (n : ℕ) (A B : E)
    (hc : 0 < C) (hd : 0 ≤ D) (e : ℝ) :
    Can d n (fun t : Bool → ℕ => fun b : E => ‖b - response A B C D (t true)‖ ≤ e) ↔
      gain C D (T d) (gap d n) * ‖C • B - D • A‖ / 2 ≤ e := by
\end{Verbatim}
\begin{proof}
All displacements have one direction $v=CB-DA$. Clearing denominators
for $x,h\ge0$ gives
\[
   Y(x+h)-Y(x)=G(x,h)v,\qquad
   G(x,h)=\frac{h}{(C+Dx)(C+D(x+h))}.
\]
Increasing $x$ increases neither the gain nor the norm of the displacement.
Increasing $h$ cannot decrease $G$, since $h/(a+Dh)$ is nondecreasing for
$a>0$ by cross multiplication. Thus $G_*=G(T,\Delta)$ controls every
ambiguous class. With the left endpoint $x$ from Section~\ref{sec:binary},
either $s=x$, or $x\ge T$ and $s-x\le\Delta$. In both cases $Y(s)$ lies
on the segment from $Y(x)$ to $Y(x)+G_*v$. Its midpoint guarantees the
claimed error.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[Slate,thick] (0,0)--(10,0);
\draw[<->,Pine,thick] (0,.33)--(5,.33) node[midway,above] {$G_*\|v\|/2$};
\draw[<->,Pine,thick] (5,.33)--(10,.33) node[midway,above] {$G_*\|v\|/2$};
\foreach \x/\val in {0/{Y(x)},10/{Y(x)+G_*v}}{\fill[Ocean] (\x,0) circle (2.5pt) node[below=3pt] {$\val$};}
\node[fill=Pine,diamond,inner sep=2pt] at (5,0) {};
\node[text=Pine,below=3pt] at (5,0) {answer};
\fill[Ember] (7.4,0) circle (2.5pt) node[below=3pt] {$Y(s)$};
\end{tikzpicture}
\captionof{figure}{Every admissible response lies on this segment. Its right endpoint may extend beyond the last feasible response. The extremal class reaches both ends.}
\end{center}

For $\Delta>0$ the grouped words with $T$ and $T+\Delta$ ones force the
same readout, and the distance between their targets is exactly
$G_*\|v\|$. The triangle inequality completes the lower bound. For
$\Delta=0$ the upper bound is already zero.
\end{proof}
When the query varies over a common set and each answer is freely
chosen after it is revealed, take the supremum of this expression. One
pair of counters serves every query, as in Theorem~\ref{thm:table}.

\clearpage
\section{Reading the error curves}
\begin{center}
\begin{tikzpicture}[x=.71cm,y=4.2cm]
\draw[guide] (0,1)--(14,1);
\draw[guide] (0,.5)--(14,.5);
\draw[->,Slate] (0,0)--(14.75,0) node[right] {$s$};
\draw[->,Slate] (0,0)--(0,1.12) node[above] {$Y$};
\foreach \y/\lbl in {0/0,0.5/{1/2},1/1}{\node[anchor=east] at (-.12,\y) {$\lbl$};}
\foreach \i in {5,9,14}{\node[below] at (\i,0) {$\i$};}
\draw[Ocean,very thick,domain=0:14,samples=75] plot (\x,{3*\x/(14+2*\x)});
\foreach \i/\y in {5/.625,9/.84375}{
 \draw[Ember,thick,dashed] (\i,0)--(\i,\y)--(15.4,\y);
 \fill[Ember] (\i,\y) circle (2.8pt);}
\draw[Ember,very thick] (15.4,.625)--(15.4,.84375);
\foreach \y/\lab in {.625/{5/8},.84375/{27/32}}{
 \fill[Ember] (15.4,\y) circle (2.6pt) node[right=3pt] {$\lab$};}
\node[fill=Pine,diamond,inner sep=2.1pt] at (15.4,.734375) {};
\node[text=Pine,right=3pt] at (15.4,.734375) {$47/64$};
\node[anchor=west,text=Ocean] at (1.35,.9) {$Y(s)=3s/(14+2s)$};
\end{tikzpicture}
\captionof{figure}{Return to the two words of Figure~\ref{fig:opening}. Give each zero value 0 and weight 1, each one value 1 and weight 3, with no added mass. The common estimate $47/64$ for these rows has error $7/64$. Averaging the counts first would give $Y(7)=3/4$ and a larger worst error of $1/8$.}\label{fig:weighted}
\end{center}
For equal weights, scalar values $-1,+1$ and no side contribution,
$Y(s)=2s/n-1$. The error becomes $\Delta/n$. Fixed depth and finite
capacities keep $T,P$ fixed, so $\Delta/n$ tends to one as $n$ grows.

\begin{center}
\begin{tikzpicture}[x=.43cm,y=.44cm]
\draw[->,Slate] (-.5,0)--(31,0) node[right] {$n$};
\draw[->,Slate] (0,-.2)--(0,9.7) node[above] {error};
\foreach \j in {2,4,6,8}{\node[anchor=east] at (-.1,\j) {$\j$};\draw[guide] (0,\j)--(29,\j);}
\foreach \i in {0,10,14,18,22,26}{\node[below] at (\i,-.25) {$\i$};}
\draw[Ocean,very thick] (0,0)--(13,0);
\foreach \i in {0,...,13}{\fill[Ocean] (\i,0) circle (1.65pt);}
\foreach \i/\j in {14/2,18/4,22/6,26/8}{
 \draw[Slate,dashed] (\i,0)--(\i,\j);
 \draw[Ocean,very thick] (\i,\j)--(\i+3,\j);
 \foreach \k in {0,1,2,3}{\fill[Ocean] (\i+\k,\j) circle (1.65pt);}
}
\draw[Ember,line width=1.2pt] (14,2) circle (4pt);
\node[anchor=east,text=Ember] at (12,4.85) {first error};
\draw[Ember,->] (12.3,4.55)--(13.8,2.43);
\end{tikzpicture}
\captionof{figure}{For the two-layer example, the optimal real count error jumps by two at lengths $14,18,22,\ldots$. Each jump adds room for one more transfer of four letters.}\label{fig:stair}
\end{center}
\key{Depth and orientation.}
For cells taking $256$ values ($M=255$), the last exact length $2T+P-1$
illustrates the effect of allowing reflections. These are arithmetic
consequences of Theorem~\ref{thm:count}, with unrestricted control and readout.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Layers & 1 & 2 & 4 & 8\\
\midrule
Nondecreasing maps only &510&1,018&2,034&4,066\\
Both orientations &511&1,531&7,659&130,291\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Relation to earlier results}
\key{Powers of one letter.}
Grazzi et al.~\cite[Theorems 1--2, Appendix B.2]{grazzi} already derive
eventual periods dividing $2^L$ for repeated input in their setting of
stacked linear recurrences. Their induction groups lower outputs into
periodic blocks. Alsmann, Noori and Lange~\cite[Lemma 2]{alsmann}
prove stabilization on a repeated letter for the fixed-precision diagonal
systems they study with nonnegative gates. Nowak, Cotterell and
Boumasmoud~\cite[Lemma J.6 and Corollary J.7]{nowak} analyze order on
finite chains and group actions. Our use of order has this precedent.
The extra information needed for a sharp finite-length bound is the
time at which the common power identity must already hold, together
with a matching realization at that timing.

\key{Classical automata.}
Ronca, Knorozova and De Giacomo~\cite[Sections 5--6]{ronca} describe
cascades of transducers, including counter components. Unary indices and
periods and the product of one unary state set per letter are classical in
the study of commutative languages~\cite[Definitions 2--3]{hoffmann}.
Here the individual machines may retain order information. Grouping
the input forces a common obstruction for all of them. The construction
shows that exactly the resulting code suffices for every symmetric
decision guarantee under the given update rules.

\key{Counting and attention.}
Wang~\cite[Theorem 1.5]{wang} gives optimal additive error
$n/2-\Theta(\sqrt{nw})$ in the regime $3\le w\le n/10$ for deterministic
read-once branching programs. There $w$ counts joint states at a position
and transitions may vary with position. Here the number of joint states
is unbounded across designs, while the way a cell updates is restricted.

He and Yu~\cite[Theorem 1, Proposition 3, Theorem 12]{he} study
observability through future softmax inputs and the cost of streaming
with a clock. Their analysis includes the geometry of adding mass to
two histories. Theorem~\ref{thm:attention} uses the geometry of a line for
a specified pair of record types. Its endpoints are forced by the cascade
itself. The decoder is free to choose an answer at the given query, without
having to supply a single continuable numerator and denominator.

\section{What the bound covers}
The limit is on the update rule. For instance, permitting a cell to copy
an old neighbor would allow a single mark to circulate on three cells
whenever a one arrives. Its location would give the count modulo three,
contradicting the power-of-two restriction here. An external clock or an
additional path to the prefix would also change the model.

All lower bounds concern the worst word of the prescribed length. They
imply no distributional error or training guarantee. The construction
charges for cells and leaves command selection and decoding unrestricted.
It need not be economical in the size of the alphabet or in the complexity
of a table of actions.

\clearpage
\section{Conclusion}
For a clockless cascade of finite chains, the capacity of each layer and
its permitted orientations determine two integers. The first records when
a repeated letter must enter a cycle. The second is a common period.
Counting completed lower blocks realizes the associated count code, one
copy per letter. An arbitrary cascade can remember other information, but
cannot use it to improve the worst-case guarantee for a symmetric task.

For a binary input the largest unresolved difference is the largest
whole number of periods that fits after reserving the two initial runs.
Its half is the exact real count error. The same pair of counts is worst
for a two-type weighted average, once the heavier type is counted.
The difference in the averages, rather than the difference in the counts,
sets the optimal error there.

\subsection*{Proof files and contributions}
The ancillary Lean project is pinned to Lean 4.37.1 and Mathlib revision
\texttt{58f6e1abecd1}. From the directory containing \texttt{lakefile.toml}
run \texttt{lake update}, \texttt{lake exe cache get} and \texttt{lake build}.
The formal development includes the layer syntax, the restricted counter
construction, the equivalence for an arbitrary predicate, the minimax
formula and the sharp thresholds. The declarations in
\texttt{Cascade/Audit.lean} report the axioms used. The only dependencies
reported were propositional extensionality, classical choice and quotient
soundness.

Ivan Litvak is the responsible contributor. He set the research task,
supplied the resources and directed preparation of the article. Codex
developed the mathematical notes and arguments, checked the literature,
wrote and ran the formal proofs, drew the figures and wrote the manuscript.
The timing and token figures in the abstract cover one measured interval
of the proof work. They exclude the antecedent project and are not an
estimate of total effort.

\begingroup
\small
\setlength{\parskip}{1pt}

\endgroup

\end{document}